%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Chromatic numbers of graphs defined by Omega (gcd (x, y)) = k},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05C15, 11N05, 11A05, 05C69},
  pdfkeywords={gcd-Omega graphs, coprime graphs, chromatic number, Chebyshev prime bounds, four-class colouring, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Chromatic numbers of graphs defined...]{Chromatic numbers of graphs defined by $\Omega (\gcd (x, y)) = k$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/gcd-omega-graph-chromatic-number}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-07-000007, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $G(n, k)$ join distinct $x, y \in \{1, \dots, n\}$ when $\Omega(\gcd(x, y)) = k$, where $\Omega$ counts prime factors with multiplicity; $k = 0$ gives the coprime graph. We prove that $\chi(G(n, k)) = \pi(\lfloor n / 2^k \rfloor) + 1$ for all $n \ge 1$ and $k \ge 0$. For $n \ge 2^k$, a scaled prime clique gives the lower bound. The upper bound splits on $R = n / 2^k$ into five regimes: an edgeless range, 46 plateau colourings lifted to all $k$ by a $2$-adic scaling theorem, a four-class colouring checked on 18 nested Hall intervals, 2 dyadic histogram certificates, and an analytic tail that uses explicit bounds derived from Chebyshev's identity. All 6/6 numbered results are checked by the Lean~4 kernel with no sorry and only the standard axioms. An exact computation of the chromatic number for all 448 pairs with $n \le 64$ and $k \le 6$ agrees with the formula. AI systems produced the proof and its formalization, and no human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/gcd-omega-graph-chromatic-number}.
\end{abstract}

\maketitle

\section{Introduction and Main Result}

Let $\Omega(m)$ count the prime factors of a positive integer $m$ with multiplicity ($\Omega(1) = 0$), and let $\pi(u)$ count primes $p \le u$. For integers $n \ge 1$ and $k \ge 0$, the \emph{gcd-Omega graph} $G(n, k)$ on $\{1, \dots, n\}$ joins distinct $x$ and $y$ precisely when $\Omega(\gcd(x, y)) = k$---a generalized coprime graph $CP(n, A) = G(n, A)$~\cite{mutharasu2014,sriram2023} with $A = \{g : \Omega(g) = k\}$. At $k = 0$ ($A = \{1\}$), this recovers the coprime graph of Erd\H{o}s and S\'ark\"ozy~\cite{es1997}, whose clique and chromatic numbers equal $\pi(n) + 1$~\cite[Theorem~3.1, Theorem~3.2]{mutharasu2014}: $\{1\} \cup \{p \le n : p \text{ prime}\}$ is a clique, and least-prime-factor colouring is proper.

For $k \ge 1$, the greatest common divisor of two adjacent vertices may be any integer $g \le n/2$ with $\Omega(g) = k$, not only $2^k$. Yet $\chi(G(n, k))$ depends on $(n, k)$ only through the integer part $\lfloor R \rfloor = \lfloor n / 2^k \rfloor$ of the ratio $R := n / 2^k$.

\begin{theorem}[Exact chromatic number of $G(n, k)$]\label{thm:main}
Using the definitions of Section~2 (Definition~\ref{def:graph}), for every integer $n \ge 1$ and every integer $k \ge 0$,
\[
  \chi(G(n, k)) = \pi(\lfloor n / 2^k \rfloor) + 1.
\]
\end{theorem}

\begin{proof}
Corollary~\ref{cor:lower} supplies the lower bound. For the upper bound, Table~\ref{tab:regimes} covers all $R = n / 2^k$ by five regimes: $R < 2$ (Proposition~\ref{prop:small-ratio}); $2 \le R < \val{plat_qmax}$ (Theorem~\ref{thm:scaling} applied to the least prime $q > R$ among the \val{plat_n} certified plateaus); and $R \ge \val{plat_qmax}$ via the four-class reduction of Section~3.1 (\nolinkurl{fourClass_upper_of_kfree}) closed by nested Hall certificates (\val{nc_n} intervals), histogram DP certificates (\val{hc_n} blocks), and the analytic tail ($R \ge 2^{\val{r5_e48}}$).
\end{proof}

For $n \ge 2^k$, the scaled prime clique $\{2^k\} \cup \{2^k p \le n : p \text{ prime}\}$ gives the lower bound (else it is~$1$). For the upper bound, $R$ splits into five exhaustive regimes (Table~\ref{tab:regimes}): an edgeless range $R < 2$; \val{plat_n} finite plateau colourings ($q \le \val{plat_qmax}$) lifted to every $k$ by $2$-adic scaling (Theorem~\ref{thm:scaling}); and for $R \ge \val{plat_qmax}$ a four-class colouring whose nested Hall condition on odd-prime multisets depends only on $R$ and closes via finite certificates up to $2^{\val{r5_e48}}$ and explicit prime bounds beyond.

\begin{table}[htbp]\papertablefit{1}
  \centering
  \caption{The five regimes proving $\chi(G(n, k)) \le \pi(\lfloor n / 2^k \rfloor) + 1$ for all $n \ge 1$ and $k \ge 0$, with Lean declarations.}
  \label{tab:regimes}
  \footnotesize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{0.33\linewidth}@{}}
    \toprule
    Regime & Ratio $R = n / 2^k$ & Lean declaration & Mechanism \\
    \midrule
    R1 & $R < 2$ & \texttt{Gcd\penalty1000{}Omega\penalty1000{}Graph\penalty1000{}Chromatic\penalty1000{}Number.\allowbreak{}small\_\allowbreak{}ratio} & Edgeless graph; $\chi = 1$ and $\pi(\lfloor R \rfloor) = 0$ \\
    R2 & $2 \le R < \val{plat_qmax}$ & \nolinkurl{Plateaus.plateau_lt_211} & Theorem~\ref{thm:scaling} and \val{plat_n} plateaus ($\val{plat_qmin} \le q \le \val{plat_qmax}$) \\
    R3 & $\val{plat_qmax} \le R \le \val{nc_hi}$ & \nolinkurl{NestedCheck.nc_211_8192} & Four-class colouring; \val{nc_n} Hall intervals (\val{nc_cuts} cuts) \\
    R4 & $\val{nc_hi} \le R \le 2^{\val{hc_hi2}}$ & \nolinkurl{HistCerts.hc_8192_2pow48} & \val{hc_n} histogram blocks ($g = \val{hc_g1}$ and $g = \val{hc_g2}$) \\
    R5 & $R \ge 2^{\val{r5_e48}}$ & \nolinkurl{AnalyticTail.analytic_tail_ge_2pow48} & Finite Rankin bound and Chebyshev bounds \\
    \bottomrule
  \end{tabular}
\end{table}

All \valratio{lean_frozen_ratio} numbered results are checked in Lean~4~\cite{lean4} with Mathlib~\cite{mathlib2020}, zero \texttt{sorry}, zero \texttt{native\_\allowbreak{}decide}, and standard axioms only. Replacing the external bounds of Rosser and Schoenfeld~\cite{rs1962} (Corollary~1, equations~(3.5) and~(3.6)) by explicit bounds derived from Chebyshev's identity~\cite{chebyshev1852} and a kernel-checked bitmask prime sieve up to $D_0 = 2^{\val{d0_exp}} = \val{d0}$ eliminates all external analytic hypotheses. Box~1 gives a standalone Python check over \val{box_pairs} pairs, and Section~4.3 details an exact formula-free verification of all \val{grid_pairs} pairs with $n \le \val{grid_n}$ and $k \le \val{grid_k}$ alongside a replay of the \val{plat_n} plateau certificates, the \val{nc_n} nested Hall intervals, and the \val{hc_n} histogram power tables.

\par\vspace{12pt}\needspace{8\baselineskip}
{\noindent\centering\footnotesize\bfseries Box 1: Self-contained Python check of $\chi(G(n,k)) = \pi(\lfloor n/2^k\rfloor) + 1$ ($n \le 30$, $k \le 4$)\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
import math
def omega(m):
    c, d = 0, 2
    while d * d <= m:
        while m % d == 0:
            c, m = c + 1, m // d
        d += 1
    return c + (m > 1)
def pi(u):
    return sum(omega(x) == 1 for x in range(2, u + 1))
def check(n, k):
    adj = {x: {y for y in range(1, n + 1)
               if y != x and omega(math.gcd(x, y)) == k}
           for x in range(1, n + 1)}
    need = pi(n >> k) + 1
    if n >= 2 << k:  # the scaled prime clique S(n, k)
        S = [1 << k] + [p << k for p in range(2, (n >> k) + 1)
                        if omega(p) == 1]
        assert len(S) == need
        assert all(y in adj[x] for x in S for y in S if x != y)
    col = {}
    def dfs(order):
        if not order:
            return True
        v, rest = order[0], order[1:]
        used = {col[u] for u in adj[v] if u in col}
        for c in range(need):
            if c not in used:
                col[v] = c
                if dfs(rest):
                    return True
                del col[v]
        return False
    assert dfs(sorted(adj, key=lambda v: -len(adj[v])))
N_MAX, K_MAX = 30, 4
for n in range(1, N_MAX + 1):
    for k in range(K_MAX + 1):
        check(n, k)
\end{Verbatim}
\par\vspace{8pt}

The box verifies that $S(n, k)$ is a clique of size $\pi(\lfloor n/2^k \rfloor) + 1$ on the \val{box_clique_pairs} pairs $(n, k)$ with $2 \cdot 2^k \le n$ and finds a colouring with that many colours on all \val{box_pairs} pairs.

\section{Definitions, Lower Bound, and Plateau Scaling}

\begin{definition}[gcd-Omega graphs, scaled clique, and coprime colouring]\label{def:graph}
Let $n \ge 1$ and $k \ge 0$ be integers, with vertex set $\{1, \dots, n\}$ (represented in Lean~4 by \texttt{Fin n} via $i \mapsto i + 1$).
\begin{enumerate}
  \item The \emph{gcd-Omega graph} $G(n, k)$ (\nolinkurl{graph}) is the simple graph on $\{1, \dots, n\}$ in which distinct $x, y$ are adjacent if and only if $\Omega(\gcd(x, y)) = k$.
  \item The \emph{scaled prime clique} $S(n, k)$ (\nolinkurl{scaledClique}) is the vertex subset
  \[
    S(n, k) := \{2^k : 2^k \le n\} \cup \{2^k p : p \text{ prime},\; 2^k p \le n\}.
  \]
  \item The \emph{least-prime-factor colouring} $c_0 : \mathbb{Z}_{\ge 1} \to \mathbb{N}$ (\nolinkurl{coprimeColour}) is defined by $c_0(1) := 0$ and $c_0(x) := \pi(\operatorname{lpf}(x))$ for $x \ge 2$, where $\operatorname{lpf}(x)$ is the least prime factor of $x$.
\end{enumerate}
\end{definition}

Write $R := n / 2^k \in \mathbb{Q}_{>0}$ and $B_R := \pi(\lfloor R \rfloor)$.

\begin{proposition}[Coprime colouring for $k = 0$]\label{prop:coprime}
For every integer $n \ge 1$, the function $c_0$ satisfies $c_0(x) \le \pi(n)$ for all $x \in \{1, \dots, n\}$, and $c_0(x) \neq c_0(y)$ whenever $x$ and $y$ are adjacent in $G(n, 0)$ (formalized as \nolinkurl{coprimeColour_proper}).
\end{proposition}

\begin{proof}
We have $c_0(1) = 0 \le \pi(n)$, and for $2 \le x \le n$, $\operatorname{lpf}(x) \le x \le n$ is prime, giving $1 \le c_0(x) \le \pi(n)$. If $x, y$ are adjacent in $G(n, 0)$, then $x \neq y$ and $\gcd(x, y) = 1$. If one equals $1$, its colour $0$ differs from the positive colour of the other; if both exceed $1$, then $\operatorname{lpf}(x) \neq \operatorname{lpf}(y)$ (otherwise their common prime divides $\gcd(x, y)$), and strict monotonicity of $\pi$ on primes yields $c_0(x) \neq c_0(y)$.
\end{proof}

\begin{proposition}[Small-ratio edgeless regime]\label{prop:small-ratio}
For all integers $n \ge 1$ and $k \ge 0$ with $n < 2 \cdot 2^k$, the graph $G(n, k)$ has no edges ($G(n, k) = \bot$), $\chi(G(n, k)) = 1$, and $\pi(\lfloor n / 2^k \rfloor) = 0$ (formalized as \nolinkurl{small_ratio}).
\end{proposition}

\begin{proof}
If $x < y$ were adjacent in $G(n, k)$, then $g := \gcd(x, y)$ has $\Omega(g) = k$, so $g \ge 2^k$; since $g \mid y$ and $y > x \ge g$, $n \ge y \ge 2g \ge 2 \cdot 2^k$, a contradiction. Thus $G(n, k)$ is edgeless on a nonempty set, so $\chi(G(n, k)) = 1$, and $\lfloor n / 2^k \rfloor \le 1$ gives $\pi(\lfloor n / 2^k \rfloor) = 0$.
\end{proof}

\begin{proposition}[Scaled prime clique]\label{prop:clique}
For all integers $n \ge 1$ and $k \ge 0$ with $2 \cdot 2^k \le n$, the subset $S(n, k)$ is a clique in $G(n, k)$ of cardinality $|S(n, k)| = \pi(\lfloor n / 2^k \rfloor) + 1$ (formalized as \nolinkurl{scaled_clique}).
\end{proposition}

\begin{proof}
Since $2^k < 2 \cdot 2^k \le n$, $S(n, k)$ is the disjoint union of $\{2^k\}$ and $\{2^k p : p \text{ prime},\, p \le \lfloor n / 2^k \rfloor\}$, giving $|S(n, k)| = \pi(\lfloor n / 2^k \rfloor) + 1$. Every distinct pair in $S(n, k)$ has $\gcd = 2^k$, and $\Omega(2^k) = k$, so $S(n, k)$ is a clique.
\end{proof}

\begin{corollary}[Universal chromatic lower bound]\label{cor:lower}
For every integer $n \ge 1$ and every integer $k \ge 0$, $\chi(G(n, k)) \ge \pi(\lfloor n / 2^k \rfloor) + 1$ (formalized as \nolinkurl{chromaticNumber_lower}).
\end{corollary}

\begin{proof}
For $n < 2 \cdot 2^k$, Proposition~\ref{prop:small-ratio} gives equality; for $2 \cdot 2^k \le n$, Proposition~\ref{prop:clique} supplies a clique of size $\pi(\lfloor n / 2^k \rfloor) + 1$.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.90\linewidth]{figures/four_class_and_nested_surplus.png}
  \caption{(a) Exact share of $Z, C, L, H$ for $k = \val{fc_k}$ at small ratios $n = \val{fc_mult}R$ ($\val{fc_r_lo} \le R \le \val{fc_r_hi}$); $Z$ (colour $0$) holds at least \val{fc_z_min_pct}\% of vertices (four-class colouring is invoked only for $R \ge \val{plat_qmax}$; plateaus govern $R < \val{plat_qmax}$). (b) The \val{nc_n} nested Hall intervals $[X, Y]$ covering $[\val{plat_qmax}, \val{nc_hi}]$: stretch $Y / X$ (bars) starts at $\val{nc_stretch_first}$ on $[\val{plat_qmax}, \val{nc_first_hi}]$ and peaks at $\val{nc_stretch_max}$ on $[\val{nc_stretch_max_lo}, \val{nc_stretch_max_hi}]$, while $\pi(X)$ (line) grows from \val{pi_plat_qmax} to \val{pi_nc_last_lo} (at $X = \val{nc_last_lo}$); every greedy interval up to $\val{nc_last_lo}$ is stretched to exact Hall surplus $\val{nc_surplus_min}$, leaving surplus $\val{nc_surplus_max}$ on the closing interval $[\val{nc_last_lo}, \val{nc_hi}]$.}
  \label{fig:fourclass}
\end{figure}

\begin{theorem}[Plateau scaling theorem]\label{thm:scaling}
Let $q$ be a prime and $K \ge 0$ be an integer satisfying $2^K q \le 3^K$. If the subgraph of $G(2^K q - 1, K)$ induced on its nonisolated vertices admits a proper $(\pi(q - 1) + 1)$-colouring, then for every integer $n \ge 1$ and every integer $k \ge 0$ with $n < 2^k q$,
\[
  \chi(G(n, k)) \le \pi(q - 1) + 1
\]
(formalized as \nolinkurl{plateau_scaling}).
\end{theorem}

\begin{proof}
Set $N := 2^K q - 1$. We inject the nonisolated vertices of $G(n, k)$ into $\{1, \dots, N\}$ while preserving adjacency in both directions; pulling back the given colouring and giving isolated vertices colour $0$ completes the proof.

If $k \le K$, take $\varphi(x) := 2^{K - k} x \le 2^{K - k}(2^k q - 1) \le N$; then $\Omega(\gcd(\varphi(x), \varphi(y))) = \Omega(\gcd(x, y)) + (K - k)$. If $k > K$ and $x \le n$ is nonisolated in $G(n, k)$, then $x$ has a neighbour $y$, so $\Omega(x) \ge \Omega(\gcd(x, y)) = k$. Writing $v := v_2(x)$, if $v < k - K$ then $x / 2^v$ has $t := \Omega(x) - v > K$ odd prime factors (each $\ge 3$), giving
\[
  x \ge 2^v \cdot 3^t \ge 2^v \cdot 3^{k - v} = 2^k \left(\tfrac{3}{2}\right)^{k - v} \ge 2^k \left(\tfrac{3}{2}\right)^K \ge 2^k q > n,
\]
impossible. Hence $2^{k - K} \mid x$, giving $1 \le \varphi(x) := x / 2^{k - K} \le \lfloor n / 2^{k - K} \rfloor < 2^K q$, so $\varphi(x) \in \{1, \dots, N\}$ is injective and satisfies $\Omega(\gcd(\varphi(x), \varphi(y))) = \Omega(\gcd(x, y)) - (k - K)$.
\end{proof}

\noindent\textbf{Nonisolated vertices and plateau certificates.} A vertex $x \in \{1, \dots, N\}$ is nonisolated in $G(N, K)$ exactly when either $\Omega(x) \ge K + 1$, or $\Omega(x) = K$ and $2x \le N$ (any neighbour $y \neq x$ has $\gcd(x, y) \mid x$ with $\Omega = K$; conversely, when $\Omega(x) \ge K + 1$, any divisor $g \mid x$ with $\Omega(g) = K$ gives $g < x$ and $\gcd(x, g) = g$, and $2x$ is a neighbour when $\Omega(x) = K$ and $2x \le N$). In \nolinkurl{Plateaus.lean} and \nolinkurl{PlateauCerts.lean}, each of the \val{plat_n} primes $q \in [\val{plat_qmin}, \val{plat_qmax}]$ is certified at the least $K_q$ with $2^{K_q} q \le 3^{K_q}$ (peaking at $K_q = \val{plat_kmax}$ for $q \in \{\val{plat_kmax_qs}\}$, with $N = 2^{\val{plat_k_qmax}} \cdot \val{plat_qmax} - 1 = \val{plat_nmax}$). Vertices are encoded by $v_2(x)$ and sorted odd primes, and properness is certified by \nolinkurl{commonCount} under \texttt{decide +kernel}. Consecutive certified primes leave no gap, so applying Theorem~\ref{thm:scaling} with the least prime $q > R$ proves $\chi(G(n, k)) \le B_R + 1$ for $2 \le R < \val{plat_qmax}$ (Regime~2).

\section{A Four-Class Colouring and Pure-Kernel Prime Bounds}

For $R \ge \val{plat_qmax}$ we use a colouring whose properness reduces to a condition on $R$ alone.

\subsection{The Four-Class Partition and Hall Rank Reservation}

Fix $n \ge 1$, $k \ge 0$ with $R = n / 2^k \ge 2$. Write $\iota(p) := \pi(p) - 1$ for prime $p$ ($\iota(2) = 0$, $\iota(3) = 1$, $\iota(5) = 2$), $\sigma(m) := \sum_{p^a \| m} a\,\iota(p)$, and $\beta := \pi(\lfloor \sqrt{R} \rfloor) + 1$. Partition $\{1, \dots, n\}$ into four disjoint classes:
\begin{align*}
  Z &:= \{x : \Omega(x) \le k\}, \\
  C &:= \{x : 2^k \mid x,\; x \neq 2^k\} \quad (\text{core}), \\
  L &:= \{x : v_2(x) < k,\; \Omega(x) = k + 1\} \quad (\text{light}), \\
  H &:= \{x : v_2(x) < k,\; \Omega(x) \ge k + 2\} \quad (\text{heavy}).
\end{align*}
For $x \in H$, let its \emph{heavy prefix} $d(x)$ be the product of its $k + 1$ smallest prime factors with multiplicity, and set $D := \{d(x) : x \in H\}$. Colour $\{1, \dots, n\}$ by
\[
  \operatorname{col}(x) := \begin{cases}
    0, & x \in Z, \\
    \pi(\operatorname{lpf}(a)), & x = 2^k a \in C, \\
    \beta + \sigma(x), & x \in L, \\
    \rho(d(x)), & x \in H,
  \end{cases}
\]
with an injection $\rho : D \to \{1, \dots, B_R\}$ chosen below.

\begin{figure}[t]
  \centering
  \includegraphics[width=0.90\linewidth]{figures/plateau_scaling_and_chebyshev_tail.png}
  \caption{(a) The \val{plat_n} plateau certificates ($\val{plat_qmin} \le q \le \val{plat_qmax}$): nonisolated vertices in $G(2^{K_q} q - 1, K_q)$ reach \val{plat_size_max} at $q = \val{plat_qmax}$ (total \val{plat_size_sum}). (b) Regime~5 coefficients in units of $R / L$ ($L \ge \val{r5_L0}$): $B_R \ge \val{r5_B}\,R/L$ exceeds $G = \val{r5_G}$ by $\val{r5_margin_G}$ and $C = \val{r5_C}$ by $\val{r5_margin_C}$.}
  \label{fig:plateau}
\end{figure}

For odd-prime multisets $Q$, write $w(Q) := \prod_{q \in Q} (q / 2)$, $\sigma(Q) := \sum_{q \in Q} \iota(q)$, $P(Q) := \max Q$, $V(Q) := w(Q \mathbin{\backslash} \{P(Q)\})$, $\mathcal{L}(R) := \{Q : |Q| \ge 2,\; w(Q) \le R / 2\}$, $\mathcal{H}(R) := \{Q : |Q| \ge 2,\; V(Q)\, P(Q)^2 \le R\}$, and $\lambda_R(u) := \max(\{\beta\} \cup \{\beta + \sigma(Q) : Q \in \mathcal{L}(R),\; P(Q) \le u\})$. Four properties establish properness of $\operatorname{col}$:
\begin{enumerate}[leftmargin=1.3em, itemsep=1pt, topsep=2pt]
  \item If $x, y \in Z$ had $\Omega(\gcd(x, y)) = k$, then $\Omega(x) = \Omega(y) = k = \Omega(\gcd(x, y))$ would force $x = \gcd(x, y) = y$, impossible. Thus $Z$ is independent; since $\pi(\operatorname{lpf}(a)) \ge 1$, $\beta \ge 1$, and $\rho(d) > \theta(Q) \ge \beta \ge 1$, colour $0$ never appears on $C \cup L \cup H$.
  \item For $x = 2^k a \in C$, $2 \le a \le \lfloor R \rfloor$ gives $1 \le \operatorname{col}(x) \le B_R$. Equal-colour vertices in $C$ share $2^k p$, so $\Omega(\gcd) \ge k + 1$; composite $a$ gives $\operatorname{lpf}(a) \le \lfloor \sqrt{a} \rfloor \le \lfloor \sqrt{R} \rfloor$, so $\operatorname{col}(2^k a) \le \beta - 1$.
  \item For $y = 2^v u \in L$ ($v < k$, $u$ odd), its odd-prime multiset $Q(y)$ has $|Q(y)| = k + 1 - v \ge 2$, and $2^k R \ge y = 2^{k+1} w(Q(y))$ gives $w(Q(y)) \le R / 2$, so $Q(y) \in \mathcal{L}(R)$. Because $w(Q(y)) \ge \tfrac{3}{4} P(Q(y))$, we get $P(Q(y)) \le 2R / 3$; also $\sigma(y) = \sigma(Q(y)) \ge |Q(y)| \ge 2$ gives $\beta + 2 \le \operatorname{col}(y) \le \lambda_R(2R / 3)$ (exceeding composite-scaled $C$). Adjacent $y, y' \in L$ satisfy $y = gp$, $y' = gp'$ for primes $p \neq p'$, so $\sigma(y) \neq \sigma(y')$. Adjacency of $y \in L$ to prime-scaled $c = 2^k p \in C$ requires $\gcd(y, c) = 2^{k - 1} p$ with $p \ge 3$ and $p \mid y$ (since $2^k \nmid y$), giving $\sigma(y) \ge \iota(p) + 1$ and $\operatorname{col}(y) \ge \beta + \pi(p) > \pi(p) = \operatorname{col}(c)$.
  \item Every $d \in D$ factors as $d = 2^v q_1 \cdots q_s = 2^k V(Q) P(Q)$ with $v < k$, $s = k + 1 - v \ge 2$, odd primes $q_1 \le \dots \le q_s = P(Q)$ forming $Q = Q(d)$, and $V(Q) \ge \tfrac{3}{2}$. Equal-prefix vertices in $H$ share $d$ ($\Omega(\gcd) \ge k + 1$). Writing $x = d \cdot m \in H$, every prime factor of $m > 1$ is $\ge P := P(Q)$, so $2^k R \ge x \ge dP = 2^k V(Q) P^2$ puts $Q \in \mathcal{H}(R)$, and every prime $r \mid x$ satisfies $r \le R / V(Q)$ (if $r \mid d$ then $r \le P < R / V(Q)$; if $r \mid m$ then $2^k R \ge dr = 2^k V(Q) Pr$). For any neighbour $y \in L \cup C$ of $x$, set $g := \gcd(x, y)$ ($\Omega(g) = k$): every prime of $g$ divides $x$ (so is $\le R / V(Q)$), and $g$ is at least the product $d / P = 2^k V(Q)$ of the $k$ smallest prime factors of $x$. If $y = gp \in L$, then $2^k R \ge y \ge 2^k V(Q) p$ gives $p \le R / V(Q)$, hence $\max Q(y) \le R / V(Q)$ and $\operatorname{col}(y) \le \lambda_R(R / V(Q))$; if $y = 2^k a \in C$ with $a$ prime, $v_2(x) < k$ forces $g = 2^{k - 1} a \mid x$, giving $a \le R / V(Q)$ and $\operatorname{col}(y) \le \pi(R / V(Q))$; composite $a$ gives $\operatorname{col}(y) \le \beta - 1$. Every neighbour of $x \in H$ in $L \cup C$ thus has colour at most $\theta(Q) := \max(\lambda_R(R / V(Q)),\; \pi(R / V(Q)),\; \beta - 1)$.
\end{enumerate}

For integer $B$ and thresholds $t_1 \ge \dots \ge t_h$, the greedy assignment $r_i = B - i + 1$ satisfies $t_i < r_i \le B$ exactly when $\#\{i : t_i \ge t_j\} \le B - t_j$ for every $j$. Setting $\rho(d(x)) := r(Q(d(x)))$, Properties~1--4 and this greedy lemma yield $\chi(G(n, k)) \le B_R + 1$ for all $k \ge 0$ whenever $\lambda_R(2R/3) \le B_R$ and some $T(Q) \ge \theta(Q)$ satisfies this nested Hall condition on all finite subsets of $\mathcal{H}(R)$ with $B = B_R$ (formalized as \nolinkurl{fourClass_upper_of_kfree}).

\subsection{Pure-Kernel Prime Sieve and Elementary Chebyshev Bounds}

Regimes~3 to~5 require exact $\pi$ on an initial range and explicit bounds beyond, proved without external hypotheses or \texttt{native\_\allowbreak{}decide}.

\begin{enumerate}
  \item \emph{Bitmask prime sieve up to $D_0 = 2^{\val{d0_exp}} = \val{d0}$ (\nolinkurl{PrimeSieve.lean}).} Repeated-doubling bit shifts over the \val{sieve_odd_primes} odd primes $p \le \val{sieve_max_prime}$ (note $\sqrt{D_0} < \val{sqrt_d0_ceil}$) mark odd composites below $D_0$. One \texttt{decide +kernel} step certifies the depth-$4$ radix-$8$ prefix tree \nolinkurl{piTree}, establishing $\texttt{piFast}(m) = \pi(m)$ for all $m \le D_0$, with $\pi(D_0) = \val{pi_d0}$.
  \item \emph{Elementary Chebyshev bounds~\cite{chebyshev1852}.} With $T(x) := \log \lfloor x \rfloor!$ and $\psi(x) := \sum_{p^a \le x} \log p$,
  \[
    T(x) - T(x/2) - T(x/3) - T(x/5) + T(x/\val{psi_lo_from})
  \]
  lies in $[\psi(x) - \psi(x/6),\, \psi(x)]$, with main term $Ax$ for $A = \tfrac{1}{2}\log 2 + \tfrac{1}{3}\log 3 + \tfrac{1}{5}\log 5 - \tfrac{1}{\val{psi_lo_from}}\log \val{psi_lo_from} = \val{cheb_A}\ldots$ (and $6A/5 = \val{cheb_A_upper}\ldots$; Diamond~\cite{diamond1982}, p.~563). Using $\log u \le u - 1$ and finite sums, \nolinkurl{ChebyshevCore.lean} proves $\psi(x) \ge \val{cheb_A_lean}\,x - \val{psi_lo_log}\log x + \val{psi_lo_add}$ ($x \ge \val{psi_lo_from}$) and $\psi(x) \le \val{psi_hi_c}\,x + \val{psi_hi_log}(\log x)^2 + \val{psi_hi_add}$ ($x \ge 1$). Dyadic cut chains via $\theta$ (\nolinkurl{Chebyshev.lean}) yield:
  \begin{align*}
    \val{cheb_lo_d0}\,\frac{x}{\log x} \le \pi(\lfloor x \rfloor) &\le \val{cheb_hi_d0}\,\frac{x}{\log x} && (x \ge D_0), \\
    \val{cheb_lo_8}\,\frac{x}{\log x} \le \pi(\lfloor x \rfloor) &\le \val{cheb_hi_8}\,\frac{x}{\log x} && (x \ge 10^8), \\
    \pi(\lfloor x \rfloor) &\le \val{cheb_hi_100}\,\frac{x}{\log x} && (x \ge e^{100}).
  \end{align*}
\end{enumerate}

Though weaker than Rosser--Schoenfeld~\cite{rs1962}, Dusart~\cite{dusart2010}, and Sylvester's refinement in Diamond~\cite{diamond1982} (p.~555), these first-principles bounds close the analytic tail; on $[D_0, 2^{\val{big_exp}}]$, $\pi(x)\log x / x$ stays in $[\val{ratio_min}, \val{ratio_max}]$ (Section~4.3).

\begin{table}[htbp]\papertablefit{2}
  \centering
  \caption{Summary of independent recomputation (\texttt{compute.py}) and Lean~4 library \texttt{Gcd\penalty5000{}Omega\penalty5000{}Graph\penalty5000{}Chromatic\penalty5000{}Number} (\val{lean_frozen_ratio} numbered results: 2 theorems, 3 propositions, 1 corollary).}
  \label{tab:stats}
  \footnotesize
  \setlength{\tabcolsep}{2.6pt}
  \begin{tabular}{@{}lrl>{\raggedright\arraybackslash}p{0.31\linewidth}@{}}
    \toprule
    Component & Count & Key parameter & Check \\
    \midrule
    Exact $\chi$ grid (Section~4.3) & \val{grid_pairs} pairs & $n \le \val{grid_n}$, $k \le \val{grid_k}$; \val{grid_edges} edges & Clique/colouring search; \val{grid_mismatches} mismatches \\
    Regime~2 plateaus & \val{plat_n} primes & $K_q \le \val{plat_kmax}$, $\le \val{plat_size_max}$ vertices & \val{plat_size_sum} vertices; direct $\gcd$ check \\
    Regime~3 Hall intervals & \val{nc_n} intervals & \val{nc_cuts} cuts; $\pi(\val{plat_qmax}) = \val{pi_plat_qmax}$, $\pi(\val{nc_hi}) = \val{pi_nc_hi}$ & Ported checker; min surplus $\val{nc_surplus_min}$ \\
    Regime~4 histograms & \val{hc_n} blocks & \val{hc_bins1} and \val{hc_bins2} bins & Power tables exact at scale \val{hc_scale} \\
    Prime sieve ($D_0 = 2^{\val{d0_exp}}$) & \val{pi_d0} primes & \val{sieve_odd_primes} odd primes $\le \val{sieve_max_prime}$ & \texttt{piFast} $= \pi$ on $[0, D_0]$ (Lean) \\
    Regime~5 finite scan & \val{tail_n_bounds} bounds & \val{tail_scan_primes} odd primes, \val{tail_blocks} blocks & Computed values below each bound \\
    Lean~4 library & \val{lean_files} files & \val{lean_lines} lines; \val{lean_frozen_ratio} numbered results & \val{lean_comparator} comparator items, \val{lean_sanity} Sanity tests \\
    \bottomrule
  \end{tabular}
\end{table}

\section{Five-Regime Assembly and Deterministic Verification}

Theorem~\ref{thm:main} follows by combining Corollary~\ref{cor:lower} with the five upper-bound regimes of Table~\ref{tab:regimes} in \nolinkurl{Basic.lean}.

\subsection{Regimes 3 and 4}

\begin{itemize}\raggedright
  \item \emph{Regime~3 ($\val{plat_qmax} \le R \le \val{nc_hi}$; \nolinkurl{NestedCheck.lean}, \nolinkurl{NestedCerts.lean}).} On each $[X, Y]$, every $Q \in \mathcal{H}(Y)$ is binned by $V(Q)$ against \val{nc_cuts} cut ratios $\val{nc_cut_list}$. For every $R \in [X, Y]$, monotonicity gives $\mathcal{H}(R) \subseteq \mathcal{H}(Y)$, $\lambda_R \le \lambda_Y$, $\theta_R \le \theta_Y$, and $B_R \ge \pi(X)$, so recursive multiset enumeration bounding $\lambda_Y$ and heavy bin counts against $B_X = \pi(X)$ certifies the full interval across all \val{nc_n} consecutive intervals (Figure~\ref{fig:fourclass}(b)) with endpoints
  \begin{align*}
    &\val{nc_endpoints_1}, \\
    &\val{nc_endpoints_2},
  \end{align*}
  via \texttt{decide +kernel}.
  \item \emph{Regime~4 ($\val{nc_hi} \le R \le 2^{\val{hc_hi2}}$; \nolinkurl{HistCheck.lean}, \nolinkurl{HistCerts.lean}).} Splitting $R$ into bins $[2^{j/g}, 2^{(j+1)/g}]$ using integer power tables at scale $S = \val{hc_scale}$ and per-bin thresholds $T(Q) = G$ (for $V(Q) < 4$, the \val{small_v_n} prefixes $\val{small_v_list}$) and $T(Q) = C$ (for $V(Q) \ge 4$), a shift DP with stars-and-bars counting bounds $|\mathcal{H}(R)|$ using \nolinkurl{piFast} below $D_0$ and Chebyshev bounds above. Two kernel certificates ($g = \val{hc_g1}$ on $[2^{\val{hc_lo1}}, 2^{\val{hc_hi1}}]$, \val{hc_bins1} bins; $g = \val{hc_g2}$ on $[2^{\val{hc_lo2}}, 2^{\val{hc_hi2}}]$, \val{hc_bins2} bins) cover the regime.
\end{itemize}

\subsection{Regime 5: the analytic tail}

Write $L := \log R \ge \val{r5_e48} \log 2 > \val{r5_L0}$. Setting $G := \lfloor \val{r5_G}\, R / L \rfloor$ ($V(Q) < 4$) and $C := \lfloor \val{r5_C}\, R / L \rfloor$ ($V(Q) \ge 4$) closes three rational inequalities (Table~\ref{tab:ledger}; formalized as \nolinkurl{analytic_tail_ge_2pow48}). First, $\lfloor R \rfloor \ge 10^8$ gives $\pi(\lfloor R \rfloor) \ge \val{r5_pi_lo}\lfloor R \rfloor / \log \lfloor R \rfloor$ and $B_R \ge \val{r5_B}\, R / L$. Second, $\beta \le \val{r5_beta}\, R / L$ and light-neighbour $\sigma$-excess $\le \val{r5_light}\, R / L$, paired via $\pi(\lfloor x \rfloor) \le \val{r5_pi_hi}\, x / \log x$ with $\log(2R/3) \ge \val{r5_log23}\, L$ ($\pi(2R/3) \le \val{r5_p23}\, R / L$) and---since $R / V(Q) \le R / 4$ when $V(Q) \ge 4$---with $\log(R/4) \ge \val{r5_log14}\, L$ ($\pi(R/4) \le \val{r5_p14}\, R / L$), bound the colours of light vertices and of core neighbours of heavy vertices by $\val{r5_light_sum}\, R / L \le \val{r5_G}\, R / L - 1 < G$ (as $R \ge 2^{\val{r5_e48}}$), and those of light and core neighbours of heavy vertices with $V(Q) \ge 4$ by $\val{r5_core_sum}\, R / L$, hence by $C = \lfloor \val{r5_C}\, R / L \rfloor$. Third, at most $6\sqrt{R} \le \val{r5_smallV}\, R / L$ heavy prefixes have $V(Q) < 4$ ($\val{r5_smallV} + \val{r5_G} = \val{r5_hall_small} \le \val{r5_B}$), while a finite Rankin bound gives $|\mathcal{H}(R)| \le \val{r5_heavy}\, R / L$ ($\val{r5_heavy} + \val{r5_C} = \val{r5_hall_big} \le \val{r5_B}$), consuming margins $B_R - G \ge \val{r5_margin_G}\, R / L$ and $B_R - C \ge \val{r5_margin_C}\, R / L$ (Figure~\ref{fig:plateau}(b)).

\begin{table}[t]\papertablefit{3}
  \centering
  \caption{Regime~5 coefficient ledger (units of $R / L$; Lean constants rechecked in exact rationals, Section~4.3). Integer colours bounded by $\val{r5_core_sum}\,R/L$ are at most $C = \lfloor \val{r5_C}\,R/L \rfloor$.}
  \label{tab:ledger}
  \footnotesize
  \setlength{\tabcolsep}{3pt}
  \begin{tabular}{@{}lr@{}}
    \toprule
    Quantity & Coefficient \\
    \midrule
    Prime budget $B_R$ (lower bound) & $\val{r5_B}$ \\
    Threshold $G$ ($V < 4$) & $\val{r5_G}$ \\
    Threshold $C$ ($V \ge 4$) & $\val{r5_C}$ \\
    Light vertices: $\beta + \pi(2R/3) + \sigma$ excess & $\val{r5_light_sum}$ \\
    Neighbours, $V \ge 4$: $\beta + \pi(R/4) + \sigma$ excess & $\val{r5_core_sum}$ \\
    Hall, $V < 4$: small prefixes $+\,G$ & $\val{r5_hall_small}$ \\
    Hall, $V \ge 4$: $|\mathcal{H}(R)| + C$ & $\val{r5_hall_big}$ \\
    \bottomrule
  \end{tabular}
\end{table}

The finite Rankin bound (\texttt{Finset.\allowbreak{}prod\_\allowbreak{}sum} and geometric sums) avoids series and integration using cutoff $T = \val{tail_scan_cut}$ ($\val{r5_L0} \le L \le 60$), $\val{tail_mid_cut}$ ($60 \le L \le 220$), $D_0$ ($220 \le L \le 1500$), and $\lfloor L^2 \rfloor$ ($L \ge 1500$). Scanning the \val{tail_scan_primes} odd primes in $[3, \val{tail_scan_cut}]$ and \val{tail_blocks} geometric \nolinkurl{piFast} blocks up to $D_0$ certifies \val{tail_n_bounds} rational bounds:
\begin{align*}
  S_{3/4}(\val{tail_scan_cut}) &\le \val{tb_s34_2k}, & S_{3/4}(\val{tail_mid_cut}) &\le \val{tb_s34_10k}, \\
  F_1(D_0) &\le \val{tb_f1_d0}, & F_{3/4}(D_0) &\le \val{tb_f34_d0}, \\
  \operatorname{tail}_1(\val{tail_scan_cut}, D_0) &\le \val{tb_tail_2k}, & \operatorname{tail}_1(\val{tail_mid_cut}, D_0) &\le \val{tb_tail_10k},
\end{align*}
where $F_1(x) := \prod_{3 \le p \le x} \frac{p}{p - 2}$, $F_{3/4}(x) := \prod_{3 \le p \le x} (1 - (2/p)^{3/4})^{-1}$, $S_{3/4}(x) := \sum_{3 \le p \le x} (F_{3/4}(p) - 1) p^{-3/2}$, and $\operatorname{tail}_1(a, b) := \sum_{a < p \le b} F_1(p) p^{-2}$. Numerical evaluations give $\val{tv_s34_2k}$, $\val{tv_s34_10k}$, $\val{tv_f1_d0}$, $\val{tv_f34_d0}$, $\val{tv_tail_2k}$, and $\val{tv_tail_10k}$, so each certified bound exceeds its numerical value. Beyond $D_0$, dyadic Chebyshev bounds give $F_1(\lfloor y \rfloor) \le 0.0008\,(\log y)^5$, $\operatorname{tail}_1(\lfloor T \rfloor, U) \le 0.004\,(\log 2T)^4 / T$, and $F_{3/4}(\lfloor T \rfloor) \le \exp(23 + 2.6\, T^{1/4})$, closing Regime~5 for all $R \ge 2^{\val{r5_e48}}$.

\subsection{Independent recomputation}

Hermetic \texttt{compute.py} reads only the Lean bundle (\val{lean_files} \texttt{.lean} files, \val{lean_pinned} of them pinned in \texttt{receipt.json}, and \texttt{axioms.out}, \texttt{comparator.json}, \texttt{receipt.json}), never the manuscript, and performs four verifications (Table~\ref{tab:stats}). First, it computes $\chi(G(n, k))$ exactly for all \val{grid_pairs} pairs with $n \le \val{grid_n}$ and $k \le \val{grid_k}$ (Table~\ref{tab:grid}) by Bron--Kerbosch clique search and backtracking colouring, finding \val{grid_mismatches} disagreements with Theorem~\ref{thm:main}. Second, it replays all \val{plat_n} plateau certificates by direct $\gcd$ and $\Omega$, brute-forcing nonisolation for the \val{plat_brute} cases with $N \le \val{plat_brute_limit}$. Third, it ports the nested Hall check across all \val{nc_n} intervals (surplus $\val{nc_surplus_min}$ to $\val{nc_surplus_max}$, \val{nc_nodes_total} nodes), verifies both histogram power tables in exact integers, and evaluates the Euler-product bounds above. Fourth, it verifies every Regime~5 inequality in Table~\ref{tab:ledger} in exact rationals, brackets Chebyshev's $A$, and scans the primes in $(D_0, 2^{\val{big_exp}}]$ for $\pi(x)\log x / x$.

\begin{table}[tb]\papertablefit{4}
  \centering
  \caption{Exact $\chi(G(n, k))$ from formula-free clique and colouring search (sample of \val{grid_pairs} pairs, $n \le \val{grid_n}$, $k \le \val{grid_k}$).}
  \label{tab:grid}
  \footnotesize
  \setlength{\tabcolsep}{4.5pt}
  \begin{tabular}{@{}cccccc@{}}
    \toprule
    \valtable{grid_table}
    \bottomrule
  \end{tabular}
\end{table}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Gcd\penalty5000{}Omega\penalty5000{}Graph\penalty5000{}Chromatic\penalty5000{}Number} ($164$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-07-000007. Statement audit: 6/6 exact (automated check only). Witness module (Sanity.lean via GcdOmegaGraphChromaticNumber/receipt.json): 6 of 6 binder-inhabitation checks recorded in the committed Lean receipt (no third-party replay recorded in this build).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($3$ definitions, $6$ theorem signatures), $6$ of $6$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/gcd-omega-graph-chromatic-number}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}07-\allowbreak{}000007}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{5}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Exact chromatic number of $G(n, k)$ & Lean Kernel & \texttt{Gcd\penalty1000{}Omega\penalty1000{}Graph\penalty1000{}Chromatic\penalty1000{}Number.\allowbreak{}chromatic\penalty1000{}Number\_\allowbreak{}eq} \\
Proposition~\ref{prop:coprime}: Coprime colouring for $k = 0$ & Lean Kernel & \texttt{Gcd\penalty1000{}Omega\penalty1000{}Graph\penalty1000{}Chromatic\penalty1000{}Number.\allowbreak{}coprime\penalty1000{}Colour\_\allowbreak{}proper} \\
Proposition~\ref{prop:small-ratio}: Small-ratio edgeless regime & Lean Kernel & \texttt{Gcd\penalty1000{}Omega\penalty1000{}Graph\penalty1000{}Chromatic\penalty1000{}Number.\allowbreak{}small\_\allowbreak{}ratio} \\
Proposition~\ref{prop:clique}: Scaled prime clique & Lean Kernel & \texttt{Gcd\penalty1000{}Omega\penalty1000{}Graph\penalty1000{}Chromatic\penalty1000{}Number.\allowbreak{}scaled\_\allowbreak{}clique} \\
Corollary~\ref{cor:lower}: Universal chromatic lower bound & Lean Kernel & \texttt{Gcd\penalty1000{}Omega\penalty1000{}Graph\penalty1000{}Chromatic\penalty1000{}Number.\allowbreak{}chromatic\penalty1000{}Number\_\allowbreak{}lower} \\
Theorem~\ref{thm:scaling}: Plateau scaling theorem & Lean Kernel & \texttt{Gcd\penalty1000{}Omega\penalty1000{}Graph\penalty1000{}Chromatic\penalty1000{}Number.\allowbreak{}plateau\_\allowbreak{}scaling} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work and Open Questions}

\begin{itemize}[leftmargin=1.2em, itemsep=1pt, topsep=1.5pt]\raggedright
  \item \emph{Generalized coprime graphs.} Mutharasu, Mohamed Rilwan, Angel Jebitha, and Tamizh Chelvam~\cite{mutharasu2014} define $CP(n, A)$ on $\{1, \dots, n\}$ ($\gcd(x, y) \in A$) and prove $\chi = \omega$ for $A = \{1\}$ (Theorem~3.2: $G(n, 0)$, $\pi(n)+1$), $A = \{1, 2\}$ (Theorem~3.4: $\pi(n)+2$, for $n \ge 4$), and $C^{(r)} = \{1, p_1, \dots, p_r\}$ for the first $r$ primes $p_i \le \sqrt{n}$ (Theorem~3.5); Lemma~2.6 decomposes $K_n$ via $A = \{1\}$ and prime multiples. Sriram, Veeramallan, and Christopher~\cite{sriram2023} write $G(n, M)$, proving connectivity if and only if $1 \in M$ (Theorem~3.2), isolated vertices (Theorem~3.6), $\omega(G(n, \{1\})) = \pi(n)+1$ (Theorem~3.9), and $m > n/3$ for bipartiteness (Theorem~3.10). Every $\chi$ theorem in~\cite{mutharasu2014} has $1 \in A$, and~\cite{sriram2023} proves no $\chi$ result; neither treats $\Omega(\gcd(x, y)) = k$ for $k \ge 1$ or prime gcd ($k = 1$).
  \item \emph{Coprime graphs ($k = 0$) and coprime-free sets.} Erd\H{o}s and S\'ark\"ozy~\cite{es1997} studied cycles in $G(n, 0)$ (Propositions~\ref{prop:coprime} and~\ref{prop:clique} give $\chi = \pi(n) + 1$). While $c_0$ serves every $n$ at once, for $k \ge 1$ a proper colouring of $G(N, k)$ with at most $\pi(\lfloor n / 2^k \rfloor) + 1$ colours on $\{1, \dots, n\}$ for every $n \le N$ exists if and only if $N < 35 \cdot 2^k$~\cite[Corollary~4]{hughes2026nested}. Ahlswede and Khachatrian~\cite{ak1994} bound subsets of $\{1, \dots, n\}$ without $k + 1$ pairwise coprimes (Erd\H{o}s's conjecture, pp.~89--90; $k = 1$ uniqueness; counterexamples, pp.~97--98), dual to our bounds.
  \item \emph{Coprime mappings and difference-gcd graphs.} Bohman and Peng~\cite{bp2022} prove a coprime bijection between $\{\ell+1, \dots, \ell+k\}$ and $\{\ell+k+1, \dots, \ell+2k\}$ ($k \ge 4$, $0 \le \ell < k$; Theorem~1.6). Klotz and Sander~\cite{ks2007} studied $X_n$ and $X_n(D)$ on $\mathbb{Z}_n$ under $\gcd(x - y, n) \in D$, proving $\chi(X_n) = \operatorname{lpf}(n)$.
  \item \emph{Arithmetic ratio graphs and prime bounds.} Caicedo, Chartier, and Pach~\cite{ccp2020} ($G_n$: $\max(i, j)/\gcd(i, j) \le n$; Bosek's $B_n$ in Grytczuk~\cite{grytczuk2020}) reduced $n$-colourability to $n$-smooth numbers and settled special $n$ ($n+1$ or $2n+1$ prime, $p^2-p$, strong representatives), while $\chi(G_n) = n$ stays open ($\chi(B_n) \le 2n$, $(1+o(1))n$~\cite{grytczuk2020}); our rule is unrelated. Chebyshev~\cite{chebyshev1852} gave the $30$-identity (Diamond~\cite{diamond1982}, p.~563); Rosser--Schoenfeld~\cite{rs1962} (Corollary~1, eqs.~(3.5)--(3.6)) and Dusart~\cite{dusart2010} (Theorem~6.9) are unneeded.
\end{itemize}

{\raggedright
\noindent\textbf{Search coverage.} Initial searches and ``generalized coprime graph'' follow-ups on arXiv, zbMATH, OEIS, CORE, Google Scholar, Math.SE, and MathOverflow are summarized at \url{https://mathdiscoveries.org/results/gcd-omega-graph-chromatic-number}. No prior determination of $\chi(G(n, k))$ for $k \ge 1$ (prime gcd, $k = 1$, included) was found in the searches logged. OpenAlex and Semantic Scholar (rate-limited), MathSciNet, and paywalled works (including a paper by de~Wiljes citing~\cite{mutharasu2014}, monographs, Pomerance--Selfridge, and S\'ark\"ozy) were not searched exhaustively.\par}

\smallskip
\noindent\textbf{Open questions.}
\begin{enumerate}[leftmargin=1.4em, itemsep=1pt, topsep=1.5pt]\raggedright
  \item \emph{Distinct prime factors.} Replacing $\Omega$ by $\omega$ shifts $2^k$ to $p_k\# = 2 \cdot 3 \cdots p_k$, but the formula $\pi(\lfloor n / p_k\# \rfloor) + 1$ fails: for $k = 1$ and $n = \val{dp_n}$ it gives $\val{dp_formula}$, while $\{2, 4, 6, 8\}$ is a clique of size $\val{dp_clique}$. We do not know $\chi$ for $\omega(\gcd(x, y)) = k \ge 1$.
  \item \emph{List colouring.} Since $\chi(G(n, k)) = \omega(G(n, k))$, the fractional chromatic number is $\pi(\lfloor n / 2^k \rfloor) + 1$; we do not know whether $\operatorname{ch}(G(n, k)) = \chi(G(n, k))$ for all $n \ge 1, k \ge 0$.
\end{enumerate}

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}

{\raggedright
The Lean~4 library \texttt{Gcd\penalty5000{}Omega\penalty5000{}Graph\penalty5000{}Chromatic\penalty5000{}Number} (\val{lean_files} files, \val{lean_lines} lines) contains \texttt{Challenge.lean}, \texttt{Verify.lean}, \texttt{axioms.out}, and \texttt{Sanity.lean} (\val{lean_sanity} tests: \val{lean_positive} positive, \val{lean_negative} negative, \val{lean_nonvacuous} hypothesis-satisfiability); \texttt{receipt.json} compares all \val{lean_frozen_ratio} statements against \texttt{Challenge.lean} (\val{lean_mismatches} mismatches over \val{lean_comparator} items). Library and \texttt{compute.py}: \url{https://github.com/mathdiscoveries/gcd-omega-graph-chromatic-number}.\par}

AI systems found the scaling reduction, four-class colouring, and five-regime proof, wrote the Lean~4 formalization (Chebyshev engine and bitmask sieve), and produced this paper and its recomputation. No human mathematician has yet refereed the proof.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{big_exp}{24}{%
  \ifstrequal{#1}{box_clique_pairs}{94}{%
  \ifstrequal{#1}{box_pairs}{150}{%
  \ifstrequal{#1}{cheb_A}{0.9212920}{%
  \ifstrequal{#1}{cheb_A_lean}{0.921292}{%
  \ifstrequal{#1}{cheb_A_upper}{1.10555}{%
  \ifstrequal{#1}{cheb_hi_100}{1.122}{%
  \ifstrequal{#1}{cheb_hi_8}{1.203}{%
  \ifstrequal{#1}{cheb_hi_d0}{1.268}{%
  \ifstrequal{#1}{cheb_lo_8}{0.921}{%
  \ifstrequal{#1}{cheb_lo_d0}{0.916}{%
  \ifstrequal{#1}{d0}{524{,}288}{%
  \ifstrequal{#1}{d0_exp}{19}{%
  \ifstrequal{#1}{dp_clique}{4}{%
  \ifstrequal{#1}{dp_formula}{3}{%
  \ifstrequal{#1}{dp_n}{8}{%
  \ifstrequal{#1}{fc_k}{4}{%
  \ifstrequal{#1}{fc_mult}{16}{%
  \ifstrequal{#1}{fc_r_hi}{128}{%
  \ifstrequal{#1}{fc_r_lo}{8}{%
  \ifstrequal{#1}{fc_z_min_pct}{84}{%
  \ifstrequal{#1}{grid_chi_max}{19}{%
  \ifstrequal{#1}{grid_cols}{5}{%
  \ifstrequal{#1}{grid_edges}{43{,}680}{%
  \ifstrequal{#1}{grid_k}{6}{%
  \ifstrequal{#1}{grid_mismatches}{0}{%
  \ifstrequal{#1}{grid_n}{64}{%
  \ifstrequal{#1}{grid_pairs}{448}{%
  \ifstrequal{#1}{hc_bins1}{360}{%
  \ifstrequal{#1}{hc_bins2}{252}{%
  \ifstrequal{#1}{hc_g1}{24}{%
  \ifstrequal{#1}{hc_g2}{12}{%
  \ifstrequal{#1}{hc_hi1}{28}{%
  \ifstrequal{#1}{hc_hi2}{48}{%
  \ifstrequal{#1}{hc_lo1}{13}{%
  \ifstrequal{#1}{hc_lo2}{27}{%
  \ifstrequal{#1}{hc_n}{2}{%
  \ifstrequal{#1}{hc_scale}{100{,}000}{%
  \ifstrequal{#1}{lean_axioms}{3}{%
  \ifstrequal{#1}{lean_comparator}{11}{%
  \ifstrequal{#1}{lean_decls}{164}{%
  \ifstrequal{#1}{lean_files}{21}{%
  \ifstrequal{#1}{lean_frozen_ratio}{6/6}{%
  \ifstrequal{#1}{lean_lines}{13{,}360}{%
  \ifstrequal{#1}{lean_mismatches}{0}{%
  \ifstrequal{#1}{lean_negative}{4}{%
  \ifstrequal{#1}{lean_nonvacuous}{6}{%
  \ifstrequal{#1}{lean_pinned}{19}{%
  \ifstrequal{#1}{lean_positive}{6}{%
  \ifstrequal{#1}{lean_sanity}{16}{%
  \ifstrequal{#1}{lean_sorry}{0}{%
  \ifstrequal{#1}{nc_cut_list}{\frac{3}{2},\; 2,\; \frac{5}{2},\; 3,\; 4,\; 5,\; 6,\; 8,\; 12,\; 16,\; 24,\; 32,\; 64,\; 128,\; 256,\; 512}{%
  \ifstrequal{#1}{nc_cut_max}{512}{%
  \ifstrequal{#1}{nc_cuts}{16}{%
  \ifstrequal{#1}{nc_endpoints_1}{211, 235, 259, 288, 340, 385, 439, 528, 646, 811}{%
  \ifstrequal{#1}{nc_endpoints_2}{1009, 1288, 1663, 2224, 2995, 4078, 5641, 7909, 8192}{%
  \ifstrequal{#1}{nc_first_hi}{235}{%
  \ifstrequal{#1}{nc_hi}{8192}{%
  \ifstrequal{#1}{nc_hi_exp}{13}{%
  \ifstrequal{#1}{nc_last_lo}{7909}{%
  \ifstrequal{#1}{nc_n}{18}{%
  \ifstrequal{#1}{nc_nodes_total}{5342}{%
  \ifstrequal{#1}{nc_stretch_first}{1.11}{%
  \ifstrequal{#1}{nc_stretch_max}{1.40}{%
  \ifstrequal{#1}{nc_stretch_max_hi}{7909}{%
  \ifstrequal{#1}{nc_stretch_max_lo}{5641}{%
  \ifstrequal{#1}{nc_surplus_max}{233}{%
  \ifstrequal{#1}{nc_surplus_min}{0}{%
  \ifstrequal{#1}{pi_big}{1{,}077{,}871}{%
  \ifstrequal{#1}{pi_d0}{43{,}390}{%
  \ifstrequal{#1}{pi_nc_hi}{1028}{%
  \ifstrequal{#1}{pi_nc_last_lo}{999}{%
  \ifstrequal{#1}{pi_plat_qmax}{47}{%
  \ifstrequal{#1}{plat_brute}{4}{%
  \ifstrequal{#1}{plat_brute_limit}{1024}{%
  \ifstrequal{#1}{plat_k_qmax}{14}{%
  \ifstrequal{#1}{plat_kmax}{14}{%
  \ifstrequal{#1}{plat_kmax_q}{197}{%
  \ifstrequal{#1}{plat_kmax_qs}{197, 199, 211}{%
  \ifstrequal{#1}{plat_n}{46}{%
  \ifstrequal{#1}{plat_nmax}{3{,}457{,}023}{%
  \ifstrequal{#1}{plat_palette_max}{47}{%
  \ifstrequal{#1}{plat_qmax}{211}{%
  \ifstrequal{#1}{plat_qmin}{3}{%
  \ifstrequal{#1}{plat_size_max}{934}{%
  \ifstrequal{#1}{plat_size_sum}{17{,}952}{%
  \ifstrequal{#1}{psi_hi_add}{30}{%
  \ifstrequal{#1}{psi_hi_c}{1.10556}{%
  \ifstrequal{#1}{psi_hi_log}{1.40}{%
  \ifstrequal{#1}{psi_lo_add}{5.8}{%
  \ifstrequal{#1}{psi_lo_from}{30}{%
  \ifstrequal{#1}{psi_lo_log}{5}{%
  \ifstrequal{#1}{r5_B}{0.920}{%
  \ifstrequal{#1}{r5_C}{0.319}{%
  \ifstrequal{#1}{r5_G}{0.822}{%
  \ifstrequal{#1}{r5_L0}{33.27}{%
  \ifstrequal{#1}{r5_beta}{0.002}{%
  \ifstrequal{#1}{r5_core_sum}{0.319}{%
  \ifstrequal{#1}{r5_e48}{48}{%
  \ifstrequal{#1}{r5_hall_big}{0.919}{%
  \ifstrequal{#1}{r5_hall_small}{0.828}{%
  \ifstrequal{#1}{r5_heavy}{0.600}{%
  \ifstrequal{#1}{r5_light}{0.003}{%
  \ifstrequal{#1}{r5_light_sum}{0.821}{%
  \ifstrequal{#1}{r5_log14}{0.958}{%
  \ifstrequal{#1}{r5_log23}{0.984}{%
  \ifstrequal{#1}{r5_margin_C}{0.601}{%
  \ifstrequal{#1}{r5_margin_G}{0.098}{%
  \ifstrequal{#1}{r5_p14}{0.314}{%
  \ifstrequal{#1}{r5_p23}{0.816}{%
  \ifstrequal{#1}{r5_pi_hi}{1.203}{%
  \ifstrequal{#1}{r5_pi_lo}{0.921}{%
  \ifstrequal{#1}{r5_smallV}{0.006}{%
  \ifstrequal{#1}{ratio_max}{1.0902}{%
  \ifstrequal{#1}{ratio_min}{1.0687}{%
  \ifstrequal{#1}{sieve_max_prime}{719}{%
  \ifstrequal{#1}{sieve_odd_primes}{127}{%
  \ifstrequal{#1}{small_v_list}{\{3\},\; \{5\},\; \{7\},\; \{3, 3\},\; \{3, 5\},\; \{3, 3, 3\}}{%
  \ifstrequal{#1}{small_v_n}{6}{%
  \ifstrequal{#1}{sqrt_d0_ceil}{725}{%
  \ifstrequal{#1}{tail_blocks}{44}{%
  \ifstrequal{#1}{tail_mid_cut}{10{,}000}{%
  \ifstrequal{#1}{tail_n_bounds}{6}{%
  \ifstrequal{#1}{tail_scan_cut}{2000}{%
  \ifstrequal{#1}{tail_scan_primes}{302}{%
  \ifstrequal{#1}{tb_f1_d0}{225}{%
  \ifstrequal{#1}{tb_f34_d0}{6 \times 10^{9}}{%
  \ifstrequal{#1}{tb_s34_10k}{151}{%
  \ifstrequal{#1}{tb_s34_2k}{37}{%
  \ifstrequal{#1}{tb_tail_10k}{0.0015}{%
  \ifstrequal{#1}{tb_tail_2k}{0.006}{%
  \ifstrequal{#1}{tv_f1_d0}{208.41}{%
  \ifstrequal{#1}{tv_f34_d0}{2.28 \times 10^{9}}{%
  \ifstrequal{#1}{tv_s34_10k}{124.63}{%
  \ifstrequal{#1}{tv_s34_2k}{36.43}{%
  \ifstrequal{#1}{tv_tail_10k}{0.00119}{%
  \ifstrequal{#1}{tv_tail_2k}{0.00511}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{big_exp}{twenty-four}{%
  \ifstrequal{#1}{box_clique_pairs}{ninety-four}{%
  \ifstrequal{#1}{box_pairs}{one hundred fifty}{%
  \ifstrequal{#1}{d0}{five hundred twenty-four thousand two hundred eighty-eight}{%
  \ifstrequal{#1}{d0_exp}{nineteen}{%
  \ifstrequal{#1}{dp_clique}{four}{%
  \ifstrequal{#1}{dp_formula}{three}{%
  \ifstrequal{#1}{dp_n}{eight}{%
  \ifstrequal{#1}{fc_k}{four}{%
  \ifstrequal{#1}{fc_mult}{sixteen}{%
  \ifstrequal{#1}{fc_r_hi}{one hundred twenty-eight}{%
  \ifstrequal{#1}{fc_r_lo}{eight}{%
  \ifstrequal{#1}{fc_z_min_pct}{eighty-four}{%
  \ifstrequal{#1}{grid_chi_max}{nineteen}{%
  \ifstrequal{#1}{grid_cols}{five}{%
  \ifstrequal{#1}{grid_edges}{forty-three thousand six hundred eighty}{%
  \ifstrequal{#1}{grid_k}{six}{%
  \ifstrequal{#1}{grid_mismatches}{zero}{%
  \ifstrequal{#1}{grid_n}{sixty-four}{%
  \ifstrequal{#1}{grid_pairs}{four hundred forty-eight}{%
  \ifstrequal{#1}{hc_bins1}{three hundred sixty}{%
  \ifstrequal{#1}{hc_bins2}{two hundred fifty-two}{%
  \ifstrequal{#1}{hc_g1}{twenty-four}{%
  \ifstrequal{#1}{hc_g2}{twelve}{%
  \ifstrequal{#1}{hc_hi1}{twenty-eight}{%
  \ifstrequal{#1}{hc_hi2}{forty-eight}{%
  \ifstrequal{#1}{hc_lo1}{thirteen}{%
  \ifstrequal{#1}{hc_lo2}{twenty-seven}{%
  \ifstrequal{#1}{hc_n}{two}{%
  \ifstrequal{#1}{hc_scale}{one hundred thousand}{%
  \ifstrequal{#1}{lean_axioms}{three}{%
  \ifstrequal{#1}{lean_comparator}{eleven}{%
  \ifstrequal{#1}{lean_decls}{one hundred sixty-four}{%
  \ifstrequal{#1}{lean_files}{twenty-one}{%
  \ifstrequal{#1}{lean_lines}{thirteen thousand three hundred sixty}{%
  \ifstrequal{#1}{lean_mismatches}{zero}{%
  \ifstrequal{#1}{lean_negative}{four}{%
  \ifstrequal{#1}{lean_nonvacuous}{six}{%
  \ifstrequal{#1}{lean_pinned}{nineteen}{%
  \ifstrequal{#1}{lean_positive}{six}{%
  \ifstrequal{#1}{lean_sanity}{sixteen}{%
  \ifstrequal{#1}{lean_sorry}{zero}{%
  \ifstrequal{#1}{nc_cut_max}{five hundred twelve}{%
  \ifstrequal{#1}{nc_cuts}{sixteen}{%
  \ifstrequal{#1}{nc_first_hi}{two hundred thirty-five}{%
  \ifstrequal{#1}{nc_hi}{eight thousand one hundred ninety-two}{%
  \ifstrequal{#1}{nc_hi_exp}{thirteen}{%
  \ifstrequal{#1}{nc_last_lo}{seven thousand nine hundred nine}{%
  \ifstrequal{#1}{nc_n}{eighteen}{%
  \ifstrequal{#1}{nc_nodes_total}{five thousand three hundred forty-two}{%
  \ifstrequal{#1}{nc_stretch_max_hi}{seven thousand nine hundred nine}{%
  \ifstrequal{#1}{nc_stretch_max_lo}{five thousand six hundred forty-one}{%
  \ifstrequal{#1}{nc_surplus_max}{two hundred thirty-three}{%
  \ifstrequal{#1}{nc_surplus_min}{zero}{%
  \ifstrequal{#1}{pi_d0}{forty-three thousand three hundred ninety}{%
  \ifstrequal{#1}{pi_nc_hi}{one thousand twenty-eight}{%
  \ifstrequal{#1}{pi_nc_last_lo}{nine hundred ninety-nine}{%
  \ifstrequal{#1}{pi_plat_qmax}{forty-seven}{%
  \ifstrequal{#1}{plat_brute}{four}{%
  \ifstrequal{#1}{plat_brute_limit}{one thousand twenty-four}{%
  \ifstrequal{#1}{plat_k_qmax}{fourteen}{%
  \ifstrequal{#1}{plat_kmax}{fourteen}{%
  \ifstrequal{#1}{plat_kmax_q}{one hundred ninety-seven}{%
  \ifstrequal{#1}{plat_n}{forty-six}{%
  \ifstrequal{#1}{plat_palette_max}{forty-seven}{%
  \ifstrequal{#1}{plat_qmax}{two hundred eleven}{%
  \ifstrequal{#1}{plat_qmin}{three}{%
  \ifstrequal{#1}{plat_size_max}{nine hundred thirty-four}{%
  \ifstrequal{#1}{plat_size_sum}{seventeen thousand nine hundred fifty-two}{%
  \ifstrequal{#1}{psi_hi_add}{thirty}{%
  \ifstrequal{#1}{psi_lo_from}{thirty}{%
  \ifstrequal{#1}{psi_lo_log}{five}{%
  \ifstrequal{#1}{r5_e48}{forty-eight}{%
  \ifstrequal{#1}{sieve_max_prime}{seven hundred nineteen}{%
  \ifstrequal{#1}{sieve_odd_primes}{one hundred twenty-seven}{%
  \ifstrequal{#1}{small_v_n}{six}{%
  \ifstrequal{#1}{sqrt_d0_ceil}{seven hundred twenty-five}{%
  \ifstrequal{#1}{tail_blocks}{forty-four}{%
  \ifstrequal{#1}{tail_mid_cut}{ten thousand}{%
  \ifstrequal{#1}{tail_n_bounds}{six}{%
  \ifstrequal{#1}{tail_scan_cut}{two thousand}{%
  \ifstrequal{#1}{tail_scan_primes}{three hundred two}{%
  \ifstrequal{#1}{tb_f1_d0}{two hundred twenty-five}{%
  \ifstrequal{#1}{tb_s34_10k}{one hundred fifty-one}{%
  \ifstrequal{#1}{tb_s34_2k}{thirty-seven}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{lean_frozen_ratio}{6/6}{%
  \textbf{[MISSING RATIO: #1]}}%
}
\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{grid_table}{%
$k$ & $n = 8$ & $n = 16$ & $n = 32$ & $n = 48$ & $n = 64$ \\
\midrule
0 & 5 & 7 & 12 & 16 & 19 \\
1 & 3 & 5 & 7 & 10 & 12 \\
2 & 2 & 3 & 5 & 6 & 7 \\
3 & 1 & 2 & 3 & 4 & 5 \\
4 & 1 & 1 & 2 & 3 & 3 \\
5 & 1 & 1 & 1 & 1 & 2 \\
6 & 1 & 1 & 1 & 1 & 1 \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}